\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand\R{\mathbb R}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\rank}{rank}
\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Matroid rounding with hard discrepancy bounds]{Polynomial-time matroid rounding with hard discrepancy, covariance and information bounds}
\subjclass[2020]{Primary 05B35, 68W20; Secondary 05D40, 60G42}
\keywords{matroid base polytope, algorithmic discrepancy, vector balancing, subgaussian rounding, covariance, entropy}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Polynomial-time matroid rounding with hard discrepancy, covariance and information bounds},pdfkeywords={matroid base polytope, algorithmic discrepancy, vector balancing, subgaussian rounding, covariance, entropy}}
\begin{document}
\begin{abstract}
We construct a mean-preserving matroid sampler with the sharp simultaneous norm profile on every path, covariance bounded by a constant times the diagonal of the marginal variances, Gaussian convex domination on the face tangent, and a complete relative entropy inequality with a universal coordinate weight and no additive loss. For rational inputs the sampler uses rational transition probabilities and polynomial expected bit complexity in the independence oracle model. A deterministic moment compression gives a quadratic-size list retaining the hard bounds and covariance. Even on pairs, the sharp unconstrained covariance factor one is incompatible with a universal hard discrepancy bound, and Gaussian domination can require exponential support.
\end{abstract}
\maketitle
\section{One distribution for all the tests}
Let $M$ have rank $k\ge1$ on $[n]$, let $x$ belong to its base polytope and let $F$ be the minimal face at $x$, with tangent $H=\mathrm{span}(F-F)$. Fix $A=[a_i]\in\R^{m\times n}$, $2\le p\le\infty$, and any $T\subset[n]$. Put
\[
 d=\rank(A|_H),\quad \Delta_p=\max_{e_i-e_j\in H}\|a_i-a_j\|_p,\quad
 b=\min\{\tfrac12\mathrm{diam}_1 F,\ k+|T|-2\lfloor x(T)\rfloor\},\quad t=\min(d,b).
\]
Empty maxima are zero. Write $h_2$ for binary entropy in nats and $G_H$ for a standard Gaussian on $H$.
\begin{thm}[Polynomial sampler and short list]\label{th:main}
There is a sampler of a basis indicator $X\in F$ with $\E X=x$ and $X(T)\in\{\lfloor x(T)\rfloor,\lceil x(T)\rceil\}$. On every path, for every $q\ge p$,
\begin{equation}\label{eq:prof}
 \|A(X-x)\|_q\le C\Delta_p\sqrt{\min\{p,\log(2m/t),t\}}\ t^{1/2-1/p+1/q}
\end{equation}
with zero right side at $t=0$. The same law satisfies
\begin{align}
 \Cov X&\preceq C\diag(x_i(1-x_i)),&
 X-x&\preceq_{\rm cx} C G_H,&
 H(X)&\ge c\sum_i h_2(x_i).\label{eq:law}
\end{align}
In fact, if $\pi$ is the output law and $\rho_{XQ}$ any classical--quantum state supported on that law with finite quantum register $Q$, then
\begin{equation}\label{eq:info}
 D(\rho_{XQ}\Vert\pi\otimes\rho_Q)\ge c\sum_i
 D(\rho_{X_iQ}\Vert\mathrm{Bern}(x_i)\otimes\rho_Q).
\end{equation}
Here $D$ denotes relative entropy. For an encoding of the output this says $c\sum I(X_i:Q)\le I(X:Q)$.
Alternatively a deterministic algorithm returns at most $1+n+\binom n2$ bases with weights preserving the mean, window, \eqref{eq:prof} and the covariance bound. The constants are absolute.
\end{thm}
Both algorithms use polynomially many operations for rational marginals, counting their encoding length. We use real arithmetic with comparisons, powers, elementary functions, symmetric eigendecomposition, an independence oracle and, for sampling, uniform real draws. Theorem~\ref{th:bit} below removes the real primitives for rational data. In particular the deterministic list has polynomial encoding length.

For $p=2$ the infinity error is $O(\Delta_2)$ on every output. The covariance also satisfies $C D_x$ with $D_x=\diag x-xx^\top/k$, by subtracting the $x$-weighted mean from each test. Tandon \cite[Theorem 1.1]{T} obtains $D_x$ and a short rational list in polynomial bit complexity without the discrepancy restriction. The distinction matters even with one row.
\begin{prop}[Cost of a hard cap]\label{pr:cap}
On $k$ disjoint pairs of marginal one half let $\sigma_i$ be the difference of the two indicators. If $|\sum_i\sigma_i|\le B$ on every basis and $\Cov X\preceq \gamma D_x$, then $\gamma\ge(k-B^2/k)/(k-1)$ for $k>1$. For even $k$ and $B=0$ equality holds. Any fixed Gaussian domination constant on these pairs requires $\exp(\Omega(k))$ support.
\end{prop}
\begin{proof}
Testing pair differences gives $\E\sigma\sigma^\top\preceq\gamma I$ with trace $k$. The all-ones unit direction consumes at most $B^2/k$ of the trace. Uniform balanced signs give covariance $k/(k-1)$ times the projection off constants, giving equality also in the original coordinates. At an atom $\sigma=v$ the statistic $\langle v,\sigma\rangle$ equals $k$. Gaussian exponential moments give mass at most $e^{-c k}$. Taking $k$ larger than any proposed squared hard constant rules out factor one by using the single difference-sum row, whose columns are $\pm1$.
\end{proof}
The hard profile and its existential coupling to information inequalities are due to \cite[Theorem 1.3]{E}. The construction here addresses Question 12.1 there, including a rational implementation. We replace selection of a global success event and subsequent mean correction by two-sided steps on which all physical bounds hold. The local spectral barrier comes from Guo, Fang and Lu \cite{G} and its constrained version in \cite[Sections 9, 11]{E}. Subisotropic covariances are central to Bansal's rounding theorem \cite[Theorem 2.5]{B}. We need only an additive approximation at each step. Half-integral transitions allow the centered-sign comparison in \cite[Theorem 15.7]{QI} to be iterated even at strongly biased marginals. This yields \eqref{eq:info} without the additive defect of a global conditioning step. The exchange characterization in \cite{A} concerns unbiased sparsification.

\section{A finite walk inside a sign polytope}
Work on a polytope of signs in $[-1,1]^N$ whose edges change at most four coordinates. A minimal face with $s$ varying coordinates has tangent dimension at least $s/4$ since the supports of an edge basis cover them. Take $K=64$ and $\eta=1/(KN)$.
\begin{lem}[Safe directions]\label{lem:safe}
Let a fixed matrix have Euclidean column norms at most one. There is a maintained state for which, while $s>8K$, any additional at most $s/(2K)$ homogeneous equations allow a computable unit tangent direction. Both signs of every feasible step up to an inverse polynomial length preserve the state. At $s\le8K$ any completion in the face has bounded absolute row error from the initial point.
\end{lem}
\begin{proof}
Discard entries of magnitude below $1/(4N)$ at total row error at most $1/2$. Divide by two and pad each column to unit length with two equal private entries. Every nonzero magnitude is at least $1/(8N)$.

We give the state of \cite[Lemmas 9.1 and 11.1]{E}. Center each row at the initial point. Maintain its retained vector $a$, its tracked discrepancy $D$ (absorbing a deleted term at its current value into the offset), and $Q=\|a\|^2$. Delete fixed entries and repeatedly delete $a_j^2>Q/K$. A large row $Q>K^2$ is kept at $D=0$. A medium row $0<Q\le K^2$ uses a nonincreasing scale $\sqrt Q\le r\le K$, $r^2<4Q$, reset to $\sqrt Q$ when first medium or when the old scale would violate this bound. Write $p_a=a\circ a$. For each sign $\sigma$ maintain
\[
 u_\sigma=(\sigma D-2K^3)/r+\sum_j a_j^2(1-z_j^2)/(2r^2)+12K\le0.
\]
On active coordinates form
\[
 M_0=\sum_{\rm medium,\sigma}\frac{K^2e^{u_\sigma/(2K)}}{2r^4}p_a p_a^\top
 +K^{-1}\sum_{\rm large}\diag p_a+\eta{\bf1}{\bf1}^\top,\qquad
 \Psi=(\lambda_{\max}(M_0)-1)_+^3-\eta\|z\|^2.
\]
The norm uses all coordinates. The cited cleanup lemma gives initial $\Psi\le0$, no increase at cleanup and terminal error at most $2K^3+20K$ before undoing normalization. It uses only the stated scale bounds and monotonicity. The direction constraints are the large rows, the gradients of $u_\sigma$ for $u_\sigma\ge-1$, the additional equations and $\nabla\Psi$. By the trace inequality (9.1) of \cite{E} there is a unit vector in this intersection with $\Psi''[v,v]\le-2\eta$ whenever $\Psi\le0$. Compute a least eigenvector of the restricted Hessian.

Along a feasible unit segment of length at most $1/8$ the near constraints hold by concavity and the others by $\|\nabla u_\sigma\|\le2$. Here $r\ge1/(8N)$, $\|p_a\|\le r^2$, $|u_\sigma''|\le1$, and $u_\sigma'''=0$ before cleanup. Consequently the first three derivatives of $M_0$ have norm at most $L=100 K^2(1+\text{number of padded rows})$. The top gap is at least $\eta$ by the nonnegative top vector of $M_0-\eta{\bf1}{\bf1}^\top$ and interlacing on $\mathbf1^\perp$. Differentiating the unit eigenvector equation gives $|\lambda'|\le L$, $\|v_{\rm top}'\|\le L/\eta$, $|\lambda''|\le L+2L^2/\eta$ and $|\lambda'''|\le 30(L+1)^3/\eta^2$ by a second differentiation on the orthogonal complement. Starting from $\lambda\le 1+K^{-1/3}$, on length $1/(8L)$ the second derivative of $\Psi$ has Lipschitz constant at most $10^4(L+1)^3/\eta^2$, including the join at one. Taking length at most $\eta^3/(10^5(L+1)^3)$ proves nonincrease in both directions.
\end{proof}
\begin{lem}[Mixing directions]\label{lem:mix}
Suppose a rule can return a unit direction satisfying any extra $\lfloor s/(16K)\rfloor$ equations beyond its permanent restrictions. For $\delta>0$ one can compute a list of admissible directions with average outer product $U$ satisfying
\[
 U\preceq C_0\diag U+\delta I,\qquad C_0=32K,
\]
in $O(1+C_0^2/\delta^2)$ calls. Here $\diag U$ retains just the diagonal.
\end{lem}
\begin{proof}
For any $Q\succeq0$ normalize by its diagonal on nonzero coordinates. The normalized trace is at most $s$, so imposing orthogonality after diagonal scaling to eigenvectors above $C_0$ costs at most $\lfloor s/(16K)\rfloor$ equations. The returned $v$ has $\langle Q,B_v\rangle\le0$ where $B_v=vv^\top-C_0\diag(v_i^2)$. Starting with $S=0$ choose $Q=S_+$, the positive part, and add $B_v$ to $S$. The squared distance to the negative semidefinite cone increases by at most $(1+C_0)^2$, using the old negative part as competitor. Divide by the number of steps.
\end{proof}
Given lengths $a_v,b_v>0$ to the face boundary in the positive and negative directions, each capped at a common $h$, mix directions with probabilities proportional to $1/(a_v b_v)$ and use the mean-zero choice between $a_v v$ and $-b_v v$. The step $\xi$ has conditional covariance $\kappa U$ where $\kappa$ is the harmonic mean of the products. Impose $z\cdot v=0$. On every path $\|z\|^2$ then increases by $\|\xi\|^2$. Each step is full or drops the face, giving at most $N/h^2+N$ steps before any additional stopping rules.

\section{Deterministic control of the light rows and the norm}
Suppose the feature columns have $\ell_p$ norm at most one and image rank at most $r\le m$. When $s>8r$ first walk in $\ker A$ until $s\le8r$, retaining $z\cdot v=0$ and Lemma~\ref{lem:mix}. For $s>8K$ there is room by dimension. For smaller $s>8r$ use any kernel tangent and take a mean-zero step to the two endpoints. If $r=0$ use this rank reduction down to a vertex. A final stage started with at most $8K$ active coordinates can be treated as one bounded mean-preserving transition. In the following $N_0$ is the number active after rank reduction. Stop if it is zero. The crude bound $2N_0\le16r$ gives the $r$ branch when $p\ge r$, since $r^{1/p}\le e^{1/e}$. For this branch continue with the same mixing walk but no physical constraints. For the other branches proceed as follows.

First take $2\le p\le\max(2,2\log(m/r))$. Split entries once at $N_0^{-1/p}$ into heavy and light parts. Heavy column Euclidean norms are at most $N_0^{1/2-1/p}$, so apply Lemma~\ref{lem:safe} after scaling. Use phases starting with $S$ active coordinates and ending when $s\le S/2$ or $s\le8K$. For a phase displacement $w$ and light rows $l_i$ restricted at phase start, let
\[
 R=\sqrt S N_0^{-1/p},\quad u_i=\|l_i\|/R,\quad
 \alpha^2=p+\log(N_0/S),\qquad
 F(w)=\sum_{u_i>0}u_i^p\cosh(\alpha l_i w/\|l_i\|).
\]
Then $u_i\le1$, $\sum u_i^p\le N_0$ by the power mean inequality and the column bound. Also $\tr F''=\alpha^2 F$. To control the full norm use
\[
 G(w)=\left(S^{p/2}+\sum_i ((Aw)_i^2+m^{-2})^{p/2}\right)^{2/p}.
\]
We have $G(0)\le2S$, $\|Aw\|_p^2\le G(w)$ and
\[
 G''\preceq 2(p-1)G^{1-p/2} A^\top
 \diag\big(((Aw)_i^2+m^{-2})^{p/2-1}\big) A=:J,\qquad
 \tr J\le 2p S .
\]
The trace bound follows by H\"older on each column. Here $A$ on phase displacements uses just the phase columns.

Stop each light row when $|l_i w|=D\alpha R$ by further capping both step lengths, retaining its equation to phase end. Impose the gradients of $F,G$, the norm equation $z\cdot v=0$, and orthogonality to eigenvectors of $F''$ and $J$ above $128K$ times their respective traces divided by $s$. Zero matrices cost no constraints. For $s>8K$, three equations, two sets of at most $s/(128K)$ directions, fewer than $s/(64K)$ stopped rows and the mixing allowance fit within $s/(2K)$. Choose the common cap also below $(10mp(1+\alpha))^{-1}$. Along a step, $F''$ is bounded by twice its starting value in semidefinite order. The same holds for $J$ since each smoothed coordinate norm has relative change at most $mh$, and its aggregate norm changes by the same relative bound. Taylor's formula gives for a universal $C_1$
\[
 F_{\rm new}\le F(1+C_1K\alpha^2\|\xi\|^2/S),\qquad
 G_{\rm new}\le G+C_1 K p\|\xi\|^2 .
\]
The sum of squared steps in the phase is at most $S$ by the norm equation. Each stopped row contributes at least $\frac12 u_i^p e^{D\alpha^2/u_i}\ge\frac12 e^{D\alpha^2}$. Since $F\le N_0 e^{C_1K\alpha^2}$, taking $D=C_1 K+20K$ keeps their count below $S/(128K)\le s/(64K)$ throughout, including simultaneous hits. Each shortened step drops a face or stops a new row.

Summing the geometric phase bounds gives infinity error $O(\sqrt p\,N_0^{1/2-1/p})$ and $p$-error $O(\sqrt{pN_0})$, including the last bounded number of coordinates and the heavy barrier. Indeed $\sqrt{S}\sqrt{p+\log(N_0/S)}$ is increasing in $S$ and the successive phase sizes are at most $2^{-j}N_0$. Interpolation gives every $q\ge p$. For larger $p$ use $p_0=\max(2,2\log(m/r))$ after dividing columns by $m^{1/p_0-1/p}$. The lost factor $(m/r)^{1/p_0-1/p}$ is at most $\sqrt e$. Choosing the crude branch when $r$ is smallest gives \eqref{eq:prof} with $r$ in place of $t$ and unit column bound.

\section{From a local covariance to a terminal law}
\begin{lem}[A half-integral transition]\label{lem:lap}
For the sign walk started at zero the terminal sign $Z$ satisfies
$\E e^{\langle\theta,Z\rangle}\le e^{C\|\theta\|^2}$ for every $\theta$. This bound is uniform in the subproblem and its history.
\end{lem}
\begin{proof}
Use one common inverse polynomial $h$ small enough for all caps above and $h\le1/(100 N)$, $\delta=(1+m+N)^{-3}$. Up to the last bounded stage there are at most $N/h^2+N+mN$ steps. Write $D_0=16 C_0$. First suppose $|\theta_i|\le(4D_0)^{-1}$. Track
\[
 L(z)=\theta^\top z-D_0\sum_i\theta_i^2 z_i^2.
\]
The increment is $u^\top\xi-D_0\sum\theta_i^2\xi_i^2$ where $|u_i|\le 3|\theta_i|/2$. Its absolute value is below one. Using $e^a\le1+a+a^2$ there, the mean-zero property and Lemma~\ref{lem:mix}, its conditional exponential moment is bounded above by
\[
 1+(-D_0+5C_0+1)\sum_i\theta_i^2\E[\xi_i^2\mid z]+5\delta h^2\|\theta\|^2.
\]
Here the squared quadratic term after doubling is bounded by $\sum\theta_i^2\xi_i^2$, and conditioning includes the state. Iteration costs $e^{O(\|\theta\|^2)}$. Restore the quadratic term and use Hoeffding's lemma conditionally for the last bounded stage, whose displacement has norm at most $2\sqrt{8K}$. For the omitted large coordinates use $\sum|\theta_i|\le4D_0\sum\theta_i^2$ on those coordinates alone.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Work in $P=F\cap\{\lfloor x(T)\rfloor\le y(T)\le\lceil x(T)\rceil\}$. We recall the residual construction of \cite[Section 8]{E}. Intersecting a base polytope with one integer subset window preserves integrality because each exchange edge changes the subset count by at most one. A new edge comes from a two-face spanned by two exchanges, hence changes at most four coordinates. Center features within each component of the face matroid by subtracting one of its columns, putting zero on fixed coordinates. On $H$ the action is unchanged, column norms are bounded by $\Delta_p$ and rank is $d$. Throughout $P$,
\[
 \sum_i\min(y_i,1-y_i)\le b.
\]
Indeed the distance to $\mathbf1_T$ gives the second bound. The first follows by minimizing $n-|S|+2r_F(S)-k$ over subsets $S$, using the union theorem for two copies of the face matroid of rank function $r_F$.

For $2^j y$ integral, $j\ge1$, let $O$ be the odd positions, $u=2^{j-1}$ and $a=\lfloor uy\rfloor$. The polytope of $z\in[0,1]^O$ with $(a+z)/u\in P$ (extended by zero elsewhere) is a face of a windowed matroid base polytope. Indeed in the union of $u$ copies of a parallel extension with $u$ copies per element, contract $a_i$ copies and retain one extra copy on $O$. The union inequalities on totals are precisely $(a+z)(S)\le u r_F(S)$, with the fixed total $uk$ before contraction. The window after scaling has integer ends. The all-half point is feasible and $|O|\le 2^j b$. In sign coordinates apply the preceding walk there, with rank budget $r_j=\min(d,2^j b)$, yielding the next point
\[
 y'=y+2^{-j} Z_O.
\]
It has conditional mean $y$ and lies on the coarser grid. Ignore empty steps and use kernel steps alone if $d=0$.

Write $\beta=1/2-1/p+1/q\le1/2$. Since $t\le r_j\le2^jt$, summing $2^{-j}r_j^\beta$ proves the $p$ and logarithmic branches. For the $t$ branch when $t=d$ use $r_j=d$. If $t=b$ then $\|X-x\|_1\le2b$ by diameter and the two distances to $\mathbf1_T$. For $p\ge b$ this gives the desired bound directly. The exponential moments multiply conditionally with total squared scale $\sum 4^{-j}\le1/3$. For covariance each transition has conditional covariance at most $C4^{-j} I_O$ by Lemma~\ref{lem:lap}, with diagonal precisely $4^{-j}I_O$. Martingale orthogonality adds the comparisons.

To start from general rational $x$, take $u=2^J\ge n$ with $J$ minimal. Set $a=\lfloor ux\rfloor$ and use every nonintegral position as a residual coordinate. The same contraction proof gives a windowed base polytope containing $ux-a$. While the current residual face is nontrivial, take a direction of support at most four in its tangent, which exists by the edge bound and is found by enumerating supports. Move to the two boundary points with mean-preserving probabilities. In at most $n$ steps this gives a feasible dyadic point $Y$ with mean $x$ and $|Y_i-x_i|\le1/u$. This adds physical error at most $\Delta_p$, with zero error if $d=0$. It adds a bounded subgaussian scale by the bounded Euclidean diameter and each step has covariance at most four times its diagonal. Since $X-x\in H$, apply Gaussian convex comparison \cite[Theorem 1.1]{VH} on $H$.

\emph{Information without an additive defect.}
For any Hermitian $J_0$ and positive definite matrix pairs $A_i(0),A_i(1)$ put $A_i(y)=(1-y)A_i(0)+y A_i(1)$ and
\[
 \Psi_0(y)=\tr\exp\left(J_0+c\sum_i\log A_i(y_i)\right).
\]
Along an initial short-support step this function is concave for $c\le1/4$, by the multivariate form of Lieb concavity. Indeed put the moving arguments into a block diagonal matrix, repeat the fixed Hermitian term on every block and compress the logarithm by a column of scalar multiples of identities with squared coefficients $c$ (use an identity block for the unused weight). Equivalently this form follows directly from one-variable Lieb concavity by the following limit. For an isometry $V$, $\tr\exp(H+V^*\log B\,V)$ is the limit of
$\tr\exp(VHV^*+\log B-t(I-VV^*))$ as $t\to\infty$, by block spectral separation. Each finite expression is concave in $B$ by \cite{Lieb}.

For a full dyadic transition, condition on its starting point. The signs on the odd positions are centered and dominated in convex order by a universal multiple of a standard Gaussian by Lemma~\ref{lem:lap} and \cite{VH}. Apply \cite[Theorem 15.7, (15.15)]{QI} to the positive definite pairs $A_i(y_i\pm2^{-j})$ on those positions. Their midpoint is $A_i(y_i)$. The other terms are fixed and can be absorbed into $J_0$. Thus for a universal $0<c\le1/4$ we have $\E[\Psi_0(y')\mid y]\le\Psi_0(y)$ at every level. Iteration gives $\E_\pi\Psi_0(X)\le\Psi_0(x)$.

For clarity, take $A_i(v)=\rho_{vQ}^{(i)}/\pi_i(v)$ with $\rho_{vQ}^{(i)}$ the subnormalized $v$ block of $\rho_{X_iQ}$, and $J_0=(1-cn)\log\rho_Q$. Delete deterministic coordinates first, adjusting $n$, and use a faithful approximation on the support of $\rho_Q$. Then $A_i(x_i)=\rho_Q$ and the upper bound is one. Apply the Gibbs variational inequality on the direct sum indexed by bases to the exponent with $\log\pi(X)$ added. Testing the state $\rho_{XQ}$ and collecting its marginal terms gives \eqref{eq:info}. A limit removes regularization. Taking $Q$ a copy of $X$ under $\pi$ proves the entropy bound. The same calculation applies to arbitrary reweightings of the output, even when some marginal probabilities are very small.

\emph{Short list.} Pad transitions to their common polynomial length by null steps. Branch deterministically and after each elementary step eliminate affine dependencies preserving the first and all second moments of the current point in original coordinates, retaining the full state of each surviving path. Every step has the parent as mean, so moment increments add even under compression. In particular if a node has several descendants in the current list we make no attempt to preserve their old conditional probabilities. We keep their feasible state records, and impose each new transition afresh on those that survive. In one dyadic level the total of the extra $\delta h^2 I_O$ terms from Lemma~\ref{lem:mix}, scaled by $4^{-j}$, is controlled by a constant times the level's starting odd-coordinate mass times $4^{-j}$, coordinatewise. To see this under compression, also retain the $n$ indicators of the starting odd set in the intermediate moment list. The terminal bounded stage has covariance at most $8K$ times its diagonal by Cauchy--Schwarz. The diagonal second-moment increment over the level equals $4^{-j}$ times the starting odd-coordinate probabilities: retain also the initial level point and its coordinatewise products with the current point through the level, so the mixed moments remain equal to the initial second moments. The increments on every surviving path have the prescribed final squared displacement. At level ends discard these auxiliary tests. Thus covariance sums as before. At the last stage $X_i^2=X_i$, giving the stated support size.

\emph{Oracle implementation.} No clones need be stored. Feasibility along a line requires minimizing $u r_F(S)-(a+z)(S)$ plus the explicit box, total and window tests. Tight-set equations can be found by minimizing with one element forced in and another out. The intersection of all tight sets containing each element gives a generating family, since tight sets are closed under union and intersection (equivalently use a chain of their successive unions to obtain the blocks). Tangents are the kernels of these equations and the tight explicit rows. The same procedure at $x$ identifies the face blocks, with face ranks computed by greedy optimization within the face. Alternatively retain the original rank inequalities and initial tight equalities throughout. The diameter follows from matroid union. Boundary distances follow by parametric search: run a strongly polynomial comparison-and-addition submodular minimization algorithm \cite{Sch} on affine values at the unknown last feasible parameter. Resolve each comparison with a root in the current bracket by testing feasibility there. A feasible interior root is the boundary precisely if some tight inequality has outward slope, detected by the tight equations (all tight slopes there are nonnegative in the outward convention). Otherwise move the appropriate end of the bracket. The final minimizing affine slack and explicit tests determine the endpoint. When needed, vertex decompositions follow by going to a vertex in the minimal face and extending the reverse ray to a smaller face, recursively. This uses polynomially many operations even for large dyadic denominators. All step counts, state sizes and intermediate moment lists are polynomial.
\end{proof}

\section{Rational implementation and bit complexity}
The spectral construction can be carried out with rational transitions. Two points require care. A tangent equation rounded with a tiny error can leave a tight face immediately. Conversely, solving all the changing derivative equations as rational equalities can repeatedly multiply the bit length of the current point. We separate the fixed linear restrictions from the smooth tests.

\begin{thm}[Bit complexity with prescribed marginals]\label{th:bit}
For rational features and marginals and rational $p\ge2$ or $p=\infty$, the sampler of Theorem~\ref{th:main} can be implemented with polynomial expected bit complexity and a polynomial number of independence queries. All branch probabilities are rational. The hard bounds hold on every terminating path with absolute constants, and all comparisons in \eqref{eq:law} and \eqref{eq:info} hold for the sampled law. The short list with its stated hard and covariance guarantees can be constructed deterministically in polynomial bit complexity.
\end{thm}

\subsection{Precision conventions}
Let $B$ be the total input length including dimensions. All polynomials in this section are uniform in that length. Use a working exponent $p'$ no larger than $p$ with
\[
  2\le p'\le C\log(2m),\qquad
  (m/r)^{1/p'-1/p}\le C,\qquad p'\le C\log(2m/r).
\]
Handle $r=0$ directly by the kernel walk. For $r\ge1$ one may first cap $p$ at $\max(2,2\lceil\log_2(m/r)\rceil)$, then round its reciprocal up to a multiple of $1/(2\lceil\log_2(2m)\rceil)$. Apply the construction at $p'$ and multiply the column normalization by a rational upper approximation within factor two of $m^{1/p'-1/p}$. The loss after interpolation at $q\ge p$ is bounded as above. One can use the crude branch whenever $r\le p$ and $r\le 2+2\lceil\log_2(m/r)\rceil$, which compares only rational numbers and loses at most an absolute factor. Zero tests for feature differences are rational. A scale within a factor two of any nonzero column bound is obtained from its norm by rational bracketing with relative slack, for instance by evaluating the log norm after dividing by the largest magnitude. For very large finite $p$, discard summands with $p\log |x_i|<-10\log(2m)$ after rescaling, using a unit overlap in this test. This costs less than the bracketing slack. These calculations need no comparisons between unequal transcendental numbers with unknown separation.

Replace the heavy cutoff by a dyadic number in $[N_0^{-1/p'},2N_0^{-1/p'}]$ and use a rational heavy normalization within a constant factor from above. Use the chosen cutoff in $R$, so $\sum u_i^{p'}\le N_0$ still holds. Use a dyadic upper bound $\alpha_+$ within a factor two of $\alpha$ in both $F$ and the step cap. Round each stopping threshold $D\alpha_+R$ up to a dyadic number within a factor two. In the stopping count this can only increase the contribution of a stopped row. The large-row vectors are rational. Indeed the two private padding entries in each column belong to single-entry rows removed immediately, so one need never store them. For medium scales take the least power-of-two upper bound for $\sqrt Q$ at initialization and whenever the old scale ceases to satisfy $r_i^2<4Q$; these comparisons use squared rationals. Set all stopped-row right sides by the chosen rational thresholds relative to the phase start.

Call the face tangent equations, kernel equations during rank reduction, large rows and stopped light rows the hard equations. At any step their coefficients have polynomial bit length bounded in advance independently of the current position. This holds for the retained large rows because only entries are deleted. Orthogonal projection onto their common kernel has rational entries of polynomial bit length by elimination. The position determines which equations occur, never the size of their coefficients.

\begin{lem}[Rational approximate direction]\label{lem:rational}
Fix a cleaned state, $\Psi\le1/4$, satisfying the safety inequalities, and let $s>8K$. For any rational $Q_0\succeq0$ of trace at most one and any $0<\omega<1/4$, one can find a rational vector $v$ satisfying the hard equations, with $1-\omega\le\|v\|\le1$, such that
\begin{align*}
 &|z\cdot v|,\ |\nabla F\cdot v|,\ |\nabla G\cdot v|,\ |\nabla\Psi\cdot v|,
 \ |\nabla u_\sigma\cdot v|\ (u_\sigma\ge-1)\ \le\omega,\\
 &\Psi''[v,v]\le-\eta,\qquad
 v^\top M v\le (256K/s)\tr M+\omega\quad(M=F'',J),\\
 &v^\top(Q_0-C_0\diag Q_0)v\le\omega .
\end{align*}
Omit tests absent at the given stage. Work is polynomial in $B$, the current bit length and $\log(1/\omega)$. The vector's own bit length is bounded by a polynomial in $B+\log(1/\omega)$ alone.
\end{lem}
\begin{proof}
The smooth data just displayed admit a common magnitude bound $U=2^{\mathrm{poly}(B)}$ and can be evaluated to absolute error $\epsilon$ in polynomial time in $B$, the current bit length and $\log(1/\epsilon)$. Here and below one may increase $U$ to dominate dimensions, traces and all fixed numerical factors. To spell out the uniformity, $|l_i w|/\|l_i\|\le2\sqrt N$ for nonzero rows, all nonzero fixed rational entries have inverse at most $2^{\mathrm{poly}(B)}$, the smoothed coordinate norms are at least $1/m$ and their aggregate is at least one. The working powers are logarithmic in dimension. In the barrier the scales are at least $1/(8N)$ and the top eigenvalue gap is at least $\eta$. Derivatives of the top eigenvalue use the inverse on its orthogonal complement with norm at most $1/\eta$. The positive-part cube has continuous first two derivatives. Thus even a crude bound obtained by multiplying the bounds in these formulas has polynomial binary length. The tests $u_\sigma\ge-1$ use the rational scales and rational state. Elementary functions on the displayed ranges can be evaluated by range reduction and Taylor series. For rational symmetric matrices one may use characteristic polynomial root isolation and spectral projectors, as detailed below.

Choose the following extra equations on an ideal unit witness. For $M=F'',J$, use rational approximations within $\omega/100$ in operator norm and take top eigenspaces of dimension $\lfloor s/(128K)\rfloor$ of each approximation. Orthogonality to these spaces gives Rayleigh bounds $128K\tr M/s+\omega/20$, by the next-eigenvalue bound. For the last test use the positive eigenspace of
$Q_0-C_0\diag Q_0$ directly: by diagonal congruence on its nonzero support its dimension is at most $\lfloor s/C_0\rfloor$. This avoids ill-conditioned scaling. Include the norm and the two phase gradients as before. The dimension count in the phase argument leaves room for these equations. Lemma~9.1 of \cite{E} gives an ideal unit witness satisfying them, the hard equations and all the stated barrier gradients, with curvature at most $-2\eta$. In stages without a barrier use the dimension bound directly.

Here is a stable way to find the witness to the required accuracy. In the hard kernel form the sum $D$ of outer products of the soft gradient rows and of the orthogonal projectors just prescribed, including the norm row as a gradient. The ideal witness annihilates $D$. Minimize
\[
                        \Psi''+L D
\]
in Rayleigh quotient on that kernel, with $L=10^6(U+1)^4/\omega^2$ and zero curvature matrix in a stage without a barrier. A unit vector within $\eta/4$ of this minimum has curvature at most $-7\eta/4$ in a barrier stage. Its squared penalty residual is at most $(2U+1)/L$. Thus the gradient errors are at most $\omega/10$, and the components in all forbidden eigenspaces are at most $\sqrt{(2U+1)/L}$. Splitting a vector into its allowed and forbidden parts bounds each quadratic error by $3U\sqrt{(2U+1)/L}$ in addition to the allowed bound. This leaves slack for the stated inequalities.

For detail on the linear algebra, rational symmetric approximations to polynomial bit accuracy suffice in the penalized matrix by the Rayleigh variational principle. The rational matrices used to define forbidden spaces have polynomial-bit characteristic polynomials after clearing denominators, counting the current input length. Distinct roots have inverse separation of polynomial bit length by the discriminant bound applied to the square-free part. Their projectors can be evaluated by the corresponding Lagrange polynomials of the matrix; if a multiplicity straddles a cutoff choose the required number of orthogonal vectors from that projector by successive largest diagonal pivots. A nonempty orthogonal projector has a diagonal at least the reciprocal dimension. These operations and real root isolation by Sturm sequences to the indicated precision take polynomial bit work. For the last minimization one can project the rational approximation by the hard projector and put a larger positive scalar on its orthogonal complement. No gap bound for the original smooth penalized matrix is needed. Finally round the unit vector on a dyadic grid of mesh at most $\eta\omega/(10^4 N(U+1))$, project by the rational hard projector, and shorten by a rational factor just sufficient to keep the norm at most one. The slack above covers these errors. This last projection and rounding bound the output length independently of the bit lengths of the intermediate spectral projectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bit}]
Fix a common dyadic cap $h$ below all the inverse polynomial caps used above and within a constant factor of their minimum, decreasing the spectral cap by a further factor four. Take
\[
 P_0=\lceil 10^3(1+N+m)^3/h^2\rceil,\qquad
 \omega=\frac{\delta^2}{10^6 P_0(1+C_0)^2}
\]
with $\delta$ as in Lemma~\ref{lem:lap}. The following estimates apply to the first $P_0$ steps of a level.

In the mixing iteration with $S=\sum B_v$, approximate $S_+/\max(1,\tr S_+)$ by a rational positive semidefinite matrix of trace at most one within $\omega/(10(1+C_0))$ in operator norm. This is achieved by adding a scalar upper bound for the approximation error to the diagonal and scaling down, with dimension slack in the precision. Lemma~\ref{lem:rational} then gives
\[
 \langle S_+,B_v\rangle\le2\omega\max(1,\tr S_+)
 \le 2\omega(1+j(1+C_0))
\]
after $j$ calls, by the nuclear norm bound on each $B_v$. The squared distance argument of Lemma~\ref{lem:mix} now gives, after $J_0$ calls, a squared excess norm for the average at most
$(1+C_0)^2/J_0+4\omega(2+C_0)$. Take $J_0=\lceil4(1+C_0)^2/\delta^2\rceil$. The same covariance and Laplace proofs therefore hold, since $P_0\delta h^2$ is bounded by an absolute constant. The asymmetric probabilities use the step parameters in front of $v$, without normalizing this rational vector.

A full step raises squared norm by at least $h^2(1-\omega)^2-2h\omega\ge h^2/2$. Short steps can decrease it by at most $2h\omega$ and terminate on a face or a stopped row. There are at most $N+mN$ such hits. Before $P_0$ steps the sum of squared displacements in a phase is at most $S+2h\omega P_0\le2S$. The same estimates imply that $P_0$ steps cannot be reached. In the final bounded stage one may use the previous rational vertex decompositions.

For the barrier, each step adds at most $h\omega$ to $\Psi$ by Taylor's theorem and the negative curvature, since the cap absorbs the cubic term. Here $\Psi\le1/4$ gives $\lambda<1.7$ at the start and the same Lipschitz estimate for the second derivative still applies. Cleanup cannot increase it. A near safety function increases by at most $h\omega$ by concavity. All medium constraints start below $-1$ when first introduced by the bounds in \cite[Lemma 11.1]{E}; a crossing into the near zone from below $-1$ ends below $-1/2$ by the gradient bound. Cleanup decreases the existing safety functions. The total possible subsequent rise is below $1/4$. Thus the hypotheses of Lemma~\ref{lem:rational} persist. For $F,G$ the phase estimates acquire an additive error at most $4\omega$ per step and a fixed increase of their absolute quadratic constants, since the step parameter is at most twice the displacement norm. Consequently
\[
 F\le(N_0+1)\exp(C_2 K\alpha^2),\qquad G\le C_2 K p'S
\]
for an absolute $C_2$. Choosing the stopping constant $D$ with this increased $C_2$ gives the same stopped-row count by the original first-crossing argument. The permitted direction count, the physical error and the path length thus hold simultaneously by induction.

It remains to control the bit lengths of the path and the law. Store all current and phase-start positions over a common denominator, also retaining the initial position for the row offsets. The offsets are sums of fixed rational entries times stored or earlier positions. A face or stopped-row hit has step parameter equal to a slack divided by a directional coefficient. Each slack has denominator dividing the current common denominator times an integer of polynomial bit length independent of that denominator. Each directional coefficient has polynomial bit length independent of the state by the last rounding in Lemma~\ref{lem:rational}. Thus a new common denominator divisible by the previous one needs only a polynomial \emph{addition} to its bit length. Bounded kernel completions and the initial grid walk can use rational directions from the corresponding fixed linear spaces with the same property. For the small final face one can enumerate its at most $2^{8K}$ sign vertices and solve for a convex decomposition with rational weights. Rank reduction inside that small face uses at most $8K$ boundary moves before this completion. Matroid rank submodular minimization and the boundary search specified above use rational comparisons of polynomial bit length; in particular a candidate boundary is a ratio of a subset slack to a subset sum of fixed direction entries.

The transition probabilities now have polynomial bit length. Drawing from a rational distribution by uniform binary integers and rejection takes polynomial expected time and terminates almost surely. In the deterministic list, the retained state coordinates have the same bit bound independently of their probabilities. A common probability denominator increases under branching by at most the product of polynomially many transition denominators as a factor. Each affine elimination uses a rational dependence of polynomial bit length determined by the moment columns alone. Subtracting the maximal multiple until one mass vanishes increases the common denominator by another factor of polynomial bit length, independently of the old masses. There are polynomially many eliminations. This proves the deterministic assertion as well.
\end{proof}

The expectation in the bit bound concerns only the generation of rational random choices. An arbitrary rational one-coordinate marginal cannot in general be generated by a bounded number of fair bits. The deterministic list needs no random bits. Its support limitation in Proposition~\ref{pr:cap} concerns Gaussian comparison and is independent of bit precision.

\end{document}